\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={Newtonian Hard Spheres Yield a Continuum of Boltzmann Futures Despite Identical Initial Observations},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\title[Hard Spheres and a Continuum of Boltzmann Futures]{Newtonian Hard Spheres Yield a Continuum of Boltzmann Futures Despite Identical Initial Observations}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25458216}{First version: December 20, 2026}.\footnotemark[1]\quad This version: January 2, 2027.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For deterministic Newtonian hard spheres in three dimensions, knowing all initial positions and the joint conditional laws of velocities up to a growing order need not determine the macroscopic evolution. On the torus and in Euclidean space we construct, for one singular datum in each domain, a nontrivial compact connected family of global Boltzmann solutions with local conservation and exact entropy balance. They are distinct at every positive time and in Euclidean space have distinct outgoing free states. Every probability law on this family is a limit of empirical paths along common fixed particle counts in the Boltzmann--Grad regime. The preparations are entropically chaotic. Even after fixing typical positions and all velocities outside a shrinking ball, the same selection is possible with exactly matching low-order conditional laws. Separately, each individual path is attained by hard-core conditioned products with varying smooth profiles. We combine a velocity replacement in the concentrating jets of OpenAI with regular approximation, the kinetic limit theorems of Deng, Hani and Ma, and a finite moment correction.\footnotemark[2]\textsuperscript{,}\footnotemark[3]
\end{abstract}
\footnotetext[1]{Public chronology (all times UTC; \href{https://github.com/david44hello/paper_newtonian-hard-spheres-continuum-boltzmann-futures/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-20, 17:18 UTC} --- v1 (GitHub): Full PDF and \LaTeX{} source posted publicly (\url{https://github.com/david44hello/paper_newtonian-hard-spheres-continuum-boltzmann-futures/tree/v1}).
\item \textbf{2026-12-20, 17:20 UTC} --- v1 (Zenodo / DataCite DOI): Registered \href{https://doi.org/10.5281/zenodo.25458216}{doi:10.5281/zenodo.25458216} (latest version at \href{https://doi.org/10.5281/zenodo.25458215}{doi:10.5281/zenodo.25458215}).
\item \textbf{2027-01-02, 17:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25903420}{doi:10.5281/zenodo.25903420} \textperiodcentered{} \href{https://github.com/david44hello/paper_newtonian-hard-spheres-continuum-boltzmann-futures/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}Lean source link (when available): \url{https://github.com/david44hello/paper_newtonian-hard-spheres-continuum-boltzmann-futures/tree/main/lean}}
\footnotetext[3]{Polished version of paper forthcoming.}

\section{Introduction: what the observations determine}
Our results concern the following two questions.
\begin{itemize}[leftmargin=*]
\item Can distinct forward entropy solutions of one hard-sphere
Boltzmann problem all arise from deterministic particle mechanics?
We construct a continuum, including finite-mass solutions in the whole
space, and obtain each by a sequence of conditioned product preparations.
\item Can one still select between these solutions after imposing
exactly the same initial observations? We realize even arbitrary laws
on this continuum while fixing the number of particles, the law of
all positions and exterior velocities, and a growing hierarchy of
conditional velocity marginals in the remaining region.
\end{itemize}

Write $X=\mathbb T^3$ with volume one or $X=\mathbb R^3$, and
$Z=X\times\mathbb R^3$. With $b_0=|(v-v_*)\cdot\omega|$,
$\omega\in\mathbb S^2$ with area measure, the equation is
\[
 (\partial_t+v\cdot\nabla_x)F
 =\int b_0(F'F_*'-FF_*)\,dv_*\,d\omega .
\]
Here $F_*=F(t,x,v_*)$, and primes denote the exchange of the two
normal velocity components. We use $D=\partial_t+v\cdot\nabla_x$.
Write $P$ for the bilinear gain and $\nu_F$ for the frequency
$2\pi\int|v-v_*|F_*\,dv_*$.
Entropy solutions here are nonnegative $C([0,\infty);L^1(Z))$
solutions with finite absolute entropy on bounded time intervals,
satisfying the equation along almost every flight with separately
integrable gains and losses, also with every polynomial velocity
weight on such intervals. In particular the renormalized equation
holds by the chain rule. We require the local balances for
$1,v,|v|^2$ including the initial trace and the Boltzmann entropy
inequality. In fact we prove the local equality with the full
entropy production in Section~\ref{sec:gas-strong}.

\begin{theorem}\label{thm:selection}
For each $X$ there exists an unbounded compactly supported datum
$F_0$ of positive finite mass $a_0$, finite energy and finite absolute
entropy with the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item There is a compact connected set $\mathcal K$ of global
entropy solutions with datum $F_0$, containing more than one element.
Compactness holds for locally uniform $L^1$ convergence in time.
Distinct members differ at every positive time. In Euclidean space each has an
outgoing $L^1$ state, meaning a limit of $F(t,x+tv,v)$ as $t\to\infty$,
and these states distinguish the solutions.
\item There are deterministic $n_m\to\infty$, positive diameters
$\varepsilon_m$ decreasing to zero with $n_m\varepsilon_m^2\to 2a_0$,
balls $B_m$ about the origin of radii tending to zero, and integers
$K_m\to\infty$, common to all the following choices. For any Borel
probability $\Pi$ on $\mathcal K$ there are symmetric absolutely
continuous initial laws $P_m^\Pi$ for $n_m$ elastic hard spheres of
diameter $\varepsilon_m$ whose empirical probabilities can be coupled
with $F\sim\Pi$ so that, for every finite $T$,
\[
 \sup_{0\le t\le T} W_2\left(
 \frac{1}{n_m}\sum_{i=1}^{n_m}\delta_{(x_i(t),v_i(t))},
 \frac{F(t)}{a_0}\,dx\,dv\right)\ \longrightarrow\ 0
 \quad\text{in probability}.
\]
Here $W_2$ is quadratic Wasserstein distance. These ensembles are
entropically chaotic at $g_0=F_0/a_0$: fixed labeled marginals
converge in total variation to the product marginals, and the
integral of the initial density times its logarithm, divided by
$n_m$, tends to $\int g_0\log g_0$.
\item At each $m$ the environment consisting of \emph{all} initial
positions and the velocities of all labels outside $B_m$ has
exactly the same law for every $\Pi$. Given this environment, every
joint marginal of up to $K_m$ remaining velocities is identical
across $\Pi$. On common sets of environments of probability tending
to one only a vanishing fraction of velocities remain to be drawn,
and the convergence in (ii) holds also conditionally, uniformly
over these environments and the prescribed laws. Entropic chaos
is asserted before conditioning on the environment.
\item For each individual $F\in\mathcal K$, the deterministic limit
in (ii) also holds for independent samples from smooth profiles
conditioned only on spatial nonoverlap. These profiles vary with $m$
and converge in $L^1$ and entropy to $g_0$. This last assertion is
separate from the exact conditional matching in (iii).
\end{enumerate}
\end{theorem}

Thus even a single later observation can be random on the macroscopic
scale: for two distinct solutions and a fixed positive time take a
bounded continuous test separating them and give the two paths equal
weight. This also precludes ordinary propagation of chaos at that
time for this mixture, by the variance of the empirical test.
The randomness resides in the initial preparation. We prescribe
neither the growth rate of $K_m$ nor a fixed one-particle law
independent of the diameter.

\paragraph{Context and method.}
Bodineau, Gallagher, Saint-Raymond and Simonella
\cite[p.~20, \S4.2, (4.5)--(4.6)]{onesided} arrange a collision-free interval by excluding
prospective encounters. Here the possible paths themselves satisfy the
forward collision equation with its full entropy production.
OpenAI \cite[Theorem 1.2]{jets} constructed two locally conserving
periodic solutions, building on \cite{earlier}. We rely essentially on
the quantitative estimates and linear instability proof in \cite{jets}.
The kinetic limits of Deng, Hani and Ma \cite{space,periodic} concern
regular intervals. We apply them separately at each finite level,
with the diameter chosen only after constructing smooth approximations.
No uniform regular lifespan for the singular limiting datum is assumed.

The main device is to keep the spatial population of a small seed
fixed while changing its velocity distribution. A common particle
count can then be selected by averaging. Conditional probabilities
of observing a specified list of velocities depend polynomially on
a mixing parameter. A correction of vanishing total mass makes these
polynomials have the same expectations for every desired evolution.
The proof occupies the following sections.

\section{Varying the seed without moving any mass in space}\label{sec:jets}

The analytic input is the concentrating-jet construction of
\cite{jets}. Throughout this section, references beginning with O refer
to that manuscript, including the equation numbers. Its Theorem 1.2 by
itself would give neither the required approximations nor the conclusion
in Euclidean space. We use its estimates and its nonconcentration and
linear growth arguments. We give the changes in detail. We use $N$ here
for the number of jet scales, independently of any particle number.

\subsection{Two finite problems}
Write $x=(y,z)\in\mathbb R^2\times\mathbb R$, $v=(\bar v,v_3)$ in
the frame of O~\S4.1. In this section these are the \emph{construction}
coordinates. We solve
\[
 (\partial_t+v\cdot\nabla_x)F=k(t)Q_b(F,F),\qquad
 Q_b(F,F)=P^b(F,F)-F\nu_F^b.
\]
We use the full absolute-value kernel, multiplied by
$\min(1,b/|v-v_*|)$, $b\ge1$, as in O~(2.2).
The two settings are
\begin{enumerate}
\item the rotated unit torus, with $k=1$, on all positive times,
\item $\mathbb R^3$, with $k(t)=(1-at)^2$ on $[0,t_1]$, where
$a=1/t_1$ and $0<t_1\le1/32$ is fixed as in O~Lemma 6.1.
\end{enumerate}
In the second case we later undo the expanding coordinate change.
In either case use
$H(v)=e^{-|v|^2}\langle v\rangle^{-100}(1+|\bar v|^{-q})$ with
$1<q<2$, and $\|h\|_H=\operatorname{ess\,sup}|h|/H$.

For clarity, the jets at scale $s=s_j=s_0 e^{-j\eta}$, $1\le j\le N$,
have the following densities before periodization:
\[
 \mathbf{1}_{E_j^\sigma}(y)\mathbf{1}_{|z|<1/8}
 \frac K s\,\operatorname{sech}^2(\gamma z/s)\,
 d_s^{-3}J\left(\frac{v-(\sigma+\alpha\tanh(\gamma z/s))e_3}{d_s}\right),
 \qquad d_s=d_0s^{10}.
\]
Here $\sigma=\pm1$, $J$ is a smooth probability density supported in
the unit ball and the constants are those of O~(4.1)--(4.4), chosen by
O~\S11.5. The annulus $s<|y|<e^\eta s$ has both radial margins
$(e^\eta-1)s^2/16$ removed. Within it $E_j^\sigma$ uses respectively the
first and third open quarters of each period of $y_1/s^2$.
On the torus include the background $u_0$ of O~(4.5), a truncated
Maxwellian outside a fixed neighborhood of the axis segment. In space
omit the bath and all translated copies. The infinite sum with the
respective background is the construction datum. It has compact support
and finite absolute entropy by O~Lemma 4.2 (the unperiodized jets are
disjoint and have the same integrals).

Put $s=s_N$ for the following additional component. Choose a nonzero
smooth nonnegative $\rho$ supported in $|x|<1/4$ and a smooth
compactly supported velocity probability density $J_h$. Set
$\chi(x,v)=\rho(x)J_h(v)$ and choose $L_0\|\chi\|_H>1$. To the finite
datum add, in place of O~(4.6),
\begin{equation}\label{eq:packet}
 \sqrt{s}\,\rho(x/s)
 \left[(1-\theta)d_s^{-3}J(v/d_s)+\theta J_h(v)\right],
 \qquad \theta=\lambda T^{p_\mathrm{c}}\sqrt{s},\quad 0\le\lambda\le L_0 .
\end{equation}
Here $T$ is the cap horizon, $0<T\le T_0<t_1$, and $p_\mathrm{c}$ is chosen
below. Decrease $s_0$ so $\theta\le1$. Periodize this addition on the
torus. Its second term is exactly the old hot seed. Its first term
is a new cold color with zero velocity center. The spatial density of
the sum is independent of $\lambda$, even if we allow the full interval
$0\le\theta\le1$. Its mass is $O(s^{7/2})$ and the absolute entropy
integral is $O(s^{7/2}(1+|\log s|))$ by scaling the two components
and the mixing inequality. The spatial support is separated from the
other initial components. In particular, all the data have the same
limit in $L^1$ and entropy, uniformly in $\theta$.

Use the color equations O~(4.7), including the new color in the cold
sum $c$. Each cold color and the bath have only their own self-gain,
and loss against the total density. All other gains enter $h$.
Multiply every gain and loss by $k$. In the periodic problem merge the
bath and $h$ at $t_1$ and transfer each cold color to the remainder
at $L_s=s^{-1/2}$ as in O~(4.8)--(4.9). At fixed $N,b$ the positive
integral equations, continuation criterion, and continuous dependence
in the bounded $H$ norm of O~Proposition 4.3 apply: the gain is bounded
bilinear in that norm, the cutoff frequency is bounded linear, and
$0\le k\le1$. One uses free coordinates and the norm of the sum of
absolute differences over colors. This also proves continuity of the
norm of $h$ in time before any transfers. All bounds on sections below
use the integral representatives.

\subsection{The extra color and the cap}\label{sec:cap}
The original cold majorants in O~Proposition 5.3 are independent of
all other colors. Dropping the loss also allows the smaller gain in
space. For the central component let $f$ be the free transport of its
cold part and, relative to its own copy, put
\[
 M=C\sqrt{s}\,d_s^{-3}\exp\left(\frac{t}{L_s}
 -(2-t/L_s)\frac{|v|^2}{d_s^2}
 -\frac{\operatorname{dist}(x,\overline B(0,s/4))^2}{8d_s^2 L_s t}\right).
\]
For $0<t\le L_s$ we have $f\le M$ for a fixed $C$, since on its
support the distance is at most $t|v|$. Along flights
\[
 D\log M\ge L_s^{-1}(1+7|v|^2/(8d_s^2)),\qquad
 P(M,M)=M\nu_M\le C'\sqrt{s}(d_s+|v|)M.
\]
The first inequality follows by completing the square in distance
divided by $t$, and the second from the Maxwellian at each point.
Consequently $U=f+C''L_s\sqrt{s}\,d_s M$ dominates the color by the
positive comparison of O~Proposition 5.3: $U\le2M$ and $DU\ge P(U,U)$
for $C''$ sufficiently large and $s_0$ small. When $\nu_F^b\ge\kappa$
after $t_1$ on the torus, the same argument gives the additional
factor $e^{-\kappa(t-t_1)}$ there.

Use the ball of radius $s/2$ as its enlargement. The free core stays
inside it. The total sheet amplitude of $U$ is $O(\sqrt{s})$ by
domination by the centered Gaussian of width comparable to $d_s$.
This is $O(1/(s+t))$ throughout its lifetime. Its contribution to
$P(U,H)$ is at most $C\sqrt{s}H$ by O~Lemmas 3.4 and 3.6.
Outside the ball the distance exponential gives
$\exp(-c s^2/(d_s^2L_s t))$. As in O~Lemma 5.5, summing translated
copies costs at most a polynomial in $1/s$ after reserving half this
exponential. Thus the nonmain bound is $o_{s_0}(1)e^{-4|v|^2}$, and
for $t\le1$ it is bounded by $C_{A,B}t^A s^B e^{-4|v|^2}$ for every
$A,B>0$. The norm at retirement before damping costs only a power of
$1/s$. The new ball avoids all same-copy annuli. For a different copy
with an active annulus of scale $u\ge s$, an intersection would require
a lattice vector with transverse length at most $4u$ and length at
most $C(1+u^{-1/2})$, excluded by O~(4.2). Different central balls
are disjoint. These facts verify the disjointness, tail, and volume
bounds of O~\S5, including the extra volume $O(s^3)$.

Write $Z=\|h\|_H$. The gain source independent of $h$ is bounded by
$C_A t^{A-1}H$ for every $A$ up to $t_1$. Indeed at most one cold
color is main, every other color has the arbitrary-power bound, and
the bath, when present, is exponentially small in the main tubes
by O~Lemma 6.1. The central ball lies inside the same hole. Thus by
O~Lemma 6.2, for $Z\le1$ and $0\le r\le t\le t_1$,
\[
 Z(t)\le Z(r)+\int_r^t \left(\frac{C_2 Z(u)}{u+s_N}+C_Au^{A-1}\right)du .
\]
Choose $p_\mathrm{c}>C_2+1$, $A>p_\mathrm{c}+C_2+3$ as in O~(6.5). At $\lambda=0$,
$Z(t)\le C t^A$ on a uniform initial interval. At $\lambda=L_0$
the initial value exceeds $T^{p_\mathrm{c}} s_N$. By continuity, for each $N,b,T$
there is a first endpoint $\lambda_*$ of the connected interval from
zero staying strictly below $T^{p_\mathrm{c}}(t+s_N)$ on $[0,T]$. At this endpoint
the bound holds with equality somewhere. All intermediate parameters
satisfy the same upper bound. Indeed the cold and bath bounds at fixed
$N$ and the cap bound give uniform continuation and continuous
dependence up to the closed endpoint exactly as in O~Proposition 6.3.
Monotonicity of the solutions in the parameter is unnecessary.

All these solutions continue to $t_1$ with $Z\le\zeta$ for any
prescribed small $\zeta$, by the proof of O~Proposition 6.5. To check
the small-source step on $[t_b,t_1]$ with $t_b>0$, the only extra
main--bath gain is at most $C\sqrt{s_N}H$. Cross gains with other
cold colors are small by disjointness. In space only the latter
remain. Up to $t_b$, the integral inequality gives
$Z(t)\le2T^{p_\mathrm{c}-C_2}t^{C_2}+C'_A t^A$ for $T\le t\le t_b$. Choose
$t_b$ small, then $s_0,T_0$ small as in O~(6.14).

On the torus the global argument O~Lemmas 7.1--7.3 and Proposition
7.4 now applies without changing the order of choices. Specifically
the small relative entropy uses the extra initial entropy estimate,
the pointwise moment bound after $t_1/2$ uses the sheet estimate,
and the lower frequency argument uses the same two velocity balls.
In O~(7.16)--(7.18) the tube union has gained volume $O(s_N^3)$,
the extra cross-color terms contain a nonmain tail, and the extra
transfer is bounded by $Cs_N^{-C'}e^{-\kappa(L_{s_N}-t_1)}$.
These preserve the smallness in O~Lemma 7.3 and the bootstrap in
O~(7.31)--(7.32). In particular the remainder after $t_1$ is bounded
by $BH$ independently of $N,b,T$. In space no late-time argument
is required. In either setting on each required construction interval
the total is bounded by $C_N H$, uniformly in $b$ and the closed
parameter interval.

\subsection{Limits of all parameters below first contact}\label{sec:compact}
\paragraph{Uniform localization in the Euclidean case.}
Here write $s,y,w$ for time, position and velocity before the change
to physical variables. On the entire bounded time interval all the
enlarged tubes and the initial spatial supports fit in a fixed ball
of radius $R$. Outside this ball the nonmain bounds and the hot estimate
give $F_N\le C H$ uniformly in $N$ and the collision cutoff. In fact
there is a Gaussian spatial tail there. Put
\[
 d_L(y)=\min\{L,(|y|-R)_+\},\quad
\delta(s)=\tfrac14 e^{-s},\quad \beta(s)=\tfrac12+\delta(s),
\]
\[
 W_L=e^{-\delta(s)d_L^2-\beta(s)|w|^2}
       \langle w\rangle^{-100}(1+|\bar w|^{-q}).
\]
Along every flight off the velocity axis the logarithmic derivative
of $W_L$ is at least
$\delta(s)(d_L^2+|w|^2-2d_L|w|)\ge0$ almost everywhere.
Also $P(H,W_L)\le C W_L$ by the quadratic estimate of Lemma 3.7
of the periodic construction, applied to the velocity factor of $W_L$.
Indeed a velocity dilation reduces the estimate to exponent one with
uniformly comparable polynomial and axial factors.

Let $B_L(s)$ be the essential supremum of $F_N/W_L$ in the exterior.
It is finite and bounded in time for fixed $L$. Starting a backward
flight at an exterior point, stop on meeting the ball or at time zero.
The ratio at the starting time of the resulting forward segment is
at most $C$, using the exterior trace at the sphere. This follows from
absolute continuity along almost every flight and the exterior bound
$C H$ at almost all times on that segment. Dropping the loss and
majorizing the gain by $C B_L P(H,W_L)$ on the segment gives
\[
 B_L(s)\le C+C\int_0^s B_L(u)\,du .
\]
The scalar factor on collisions is at most one. Gronwall and
$L\to\infty$ give the asserted spatial decay, also at each prescribed
time by the flight representatives. The same argument with the resulting
bound in the collision integrals bounds each separate gain and loss by
$C\langle w\rangle W_\infty$ in the exterior. Thus all polynomially
weighted tails in position and velocity there are uniformly small.
On the fixed ball the finite-volume compactness estimates apply.
Return to $(t,x,v)$ for the construction variables. We claim that
for fixed $T$, as $N,b\to\infty$ with any parameters in the closed
interval just constructed, there is a subsequence converging uniformly
in weak measure topology on compact time intervals. Its limit obeys
the uncut equation with multiplier $k$, the entropy inequality and
all five local conservation laws. We include the end of the construction
interval in space.

Here are details verifying the use of the compactness argument of
O~\S8. On a fixed bounded time interval $[0,\tau]$, let $A_j(t)$
be the enlarged active tubes of scale $s_j$. For each $l\ge0$,
\[
 \int\langle v\rangle^l F_N(t,x,v)\,dv
 \le C_{l,\tau}\left(1+\sum_{j\le N}
                  \frac{\mathbf{1}_{A_j(t)}(x)}{t+s_j}\right)
\]
on the bounded spatial region, with Gaussian spatial control outside.
Indeed the central color has bounded moments even at its main
positions. The $A_j$ are disjoint with volume at most $C_\tau s_j^2$.
In a small-scale truncation discard also the central ball when
$s_N$ is below the threshold. It misses the other main tubes and
has volume $O(s_N^3)$. Thus the integral of the squared envelope on
all discarded regions over time is at most
$C_\tau\sum_{s_j<\delta}(s_j+s_j^2)$, using
$\int_0^\tau(t+s_j)^{-2}dt\le1/s_j$. The analogous bound for the
first power holds at each time. On what remains, the pointwise bound
is $C_{\delta,\tau} H(v)$. These estimates give uniform integrability
and tightness of the pair products $F_N F_{N*}$ in space, time and both
velocities with any fixed polynomial weight. They also apply to primed
products with the angular variable by the elastic substitution. In
particular the two separate collision terms are uniformly integrable
and tight, by integrating these weighted products, first on compact
sets and then using tails.

The local velocity averages converge strongly in space-time $L^1$
after extraction by O~Lemma 8.2 applied with source
$k(Q_b^+-Q_b^-)$. Products of two averages converge in measure, hence
in local $L^1$ by the preceding estimates. Separated velocity tests
therefore identify every weak pair limit with $F F_*$. The elastic
substitution, truncation in both velocities, and $b\to\infty$ identify
both collision terms. This proves the distributional equation including
the initial datum. Integrated tests have a common time modulus by
uniform integrability. Extraction on a countable determining set and
the time-slice bounds give weak $L^1$ convergence at every time and
locally uniform weak measure convergence, with polynomial moments.
In free coordinates the equation has integrable right-hand side,
giving a strongly continuous $L^1$ representative and the chain
rule along flights. The five local balances follow by collision
symmetry with absolutely convergent moment integrals.

In particular mass and energy are constant by spatial exhaustion,
using the third moment. The entropy calculation below uses only
these envelopes and the flight equation.

In space let $(s,y,w)$ denote the construction variables again. The
physical density at $(t,x,v)$ is the construction density at
\begin{equation}\label{eq:shear}
 s=\frac{t}{1+at},\qquad y=\frac{x}{1+at},\qquad w=(1+at)v-ax .
\end{equation}
The inverse map is
\[
 t=s/(1-as),\qquad x=y/(1-as),\qquad
 v=(1-as)w+ay=w+a(y-sw).
\]
Indeed $1+at=(1-as)^{-1}$ and substituting $x=(1+at)y$
in $w$ gives $w=(1+at)(v-ay)$.
The change has unit phase Jacobian, preserves free trajectories with
$ds/dt=(1+at)^{-2}$ and transforms the physical collision operator
into $(1+at)^{-4}$ times the construction operator. Indeed the
relative speed supplies one inverse factor, the partner velocity
supplies three, and the collision rule commutes with a common shift
and dilation in velocity. Thus $k(s)=(1-as)^2$ gives precisely the
physical equation for all finite $t$. The dissipation per unit physical volume has factor $(1+at)^{-7}$
from both velocity integrations and the speed. Its spatial integral
therefore has factor $(1+at)^{-4}$. With the time change this
gives $k(s)\,ds$ times the construction dissipation without its
multiplier. Entropy at a given time is unchanged. The
polynomial estimates on bounded intervals justify all physical
moments and balances, including integrations over all space by
cutoffs. Strong continuity follows by the unit Jacobian and continuity
of the linear changes on $L^1$. The initial shear is invertible.
Locally uniform weak convergence passes through the time-dependent
change by tightness and uniform continuity of tests on compact sets.

\subsection{Strong kinetic compactness and exact entropy production}
\label{sec:gas-strong}
In this subsection use $t,x,v$ for the coordinates of the jet construction,
before the change to expanding coordinates in the Euclidean case. Denote the
time multiplier of the collision operator by $0\le k(t)\le1$.
We prove that the finite kinetic approximations converge, after extraction,
in $C([0,T];L^1)$ for each finite horizon under consideration, with all
polynomial velocity weights. The limiting solutions also obey the local
entropy identity. These statements concern kinetic densities. No strong
density topology is imposed on atomic empirical measures.

\paragraph{Strong convergence of the gain.}
Take the subsequence with convergent velocity averages from the
compactness argument above. On a further subsequence
$F_N(t,x,v)\,dv$ converges weakly in velocity to $F(t,x,v)\,dv$ for almost
every $(t,x)$, by a countable dense list of compactly supported tests
and the envelopes. At almost every such point the inputs are bounded
by a common multiple, depending on the point, of a Gaussian times
$1+|\bar v|^{-q}$, $q<2$. Indeed outside the spatial sets of active
jets there is a uniform bound of this form. At a point off the
transverse axis only finitely many of the geometrically decreasing
enlargements can occur, and the extra central core shrinks to that axis.
On the torus the same assertion holds off the countably many lifted
axes, using the bounded axial lengths on $[0,T]$.

For clarity, let $h$ range over velocity densities dominated by one such
integrable envelope at a fixed point. The full gains $P(h,h)$ are
relatively compact in $L^1_v$. To prove it first cut $h$ down to
$h\le R$, $|v|\le R$. The discarded gain has uniformly small $L^1$
norm as $R\to\infty$, by the incoming mass formula
$2\pi|v-v_*|$ and the weighted tail of the envelope. The same argument
removes any cutoff on diverging relative speeds. For the bounded inputs
write the two incoming velocities as $c+r\omega,c-r\omega$, $r>0$,
and put
\[
 B_r(c)=\int_{\mathbb S^2} h(c+r\omega)h(c-r\omega)\,d\omega .
\]
The outgoing velocity has uniform direction about the center $c$
and radius $r$ by the hard-sphere scattering formula (3.2) of the
periodic construction. Taking Fourier transforms with phase
$e^{-iv\cdot\xi}$ gives, up to a fixed numerical constant,
\[
 \widehat{P(h,h)}(\xi)=
 \int_0^R r^3 \widehat B_r(\xi)
 \frac{\sin(r|\xi|)}{r|\xi|}\,dr .
\]
The $r^3$ accounts for the polar Jacobian and the relative speed.
Cauchy--Schwarz in $r$ and Plancherel in $c$ bound the squared
$H^1_v$ norm by $C_R\int_0^R\|B_r\|_2^2\,dr\le C'_R$.
The output support is bounded by energy conservation, so compactness
follows by the compact Sobolev embedding into $L^2$ on a larger ball.

Weak convergence of the input measures identifies the only possible
limit by testing the outgoing sphere formula, first on a compact
incoming velocity set and then removing the tails. Consequently the
gains converge strongly in $L^1_v$ at almost every $(t,x)$.
The loss frequencies converge locally uniformly in $v$ there, by the
same weak convergence, first-moment tails and the uniform Lipschitz
bound for truncated relative speed. Write $P_N,\nu_N$ for the gain
and frequency of the finite solution, and $P,\nu$ for those of the limit.
For each $\ell\ge0$,
\[
 \int_0^T\!\!\int \langle v\rangle^\ell
     \left( |P_N-P|+ F|\nu_N-\nu| \right)\,dx\,dv\,dt\longrightarrow0 .
\]
Indeed, at almost every point one may use higher velocity moments
to include the weight. For spatial and temporal integrability, the
velocity integrals are bounded by a constant times the sum of the
squares of the order $\ell+1$ velocity moments of $F_N,F$.
These squares are uniformly integrable: the contribution of a scale
$s$ on its enlargement is at most $C_Ts^2\int_0^T(t+s)^{-2}\,dt
\le C_Ts$, summable over the scales, with uniform tails in the
Euclidean exterior. Apply Vitali's theorem. Along flights the difference
equation has damping $k\nu_N$ and source $k(P_N-P-F(\nu_N-\nu))$.
The integrating factor bounded by one and the initial strong convergence
therefore prove the asserted uniform-in-time convergence.
In particular each compact-set extraction of the finite kinetic paths
may be performed in the strong topology, with a diagonal over integer
weights and bounded intervals. The time-dependent Euclidean change of
variables preserves $L^1$ at each time.

\paragraph{Entropy integrability.}
Set $R_j(t,x)=\int\langle v\rangle^j F(t,x,v)\,dv$.
The same estimates used to control $R_j^2$ give, for every fixed $j$,
\begin{equation}\label{eq:jet-entropy-envelope}
 \sup_{t\le T}\int \langle v\rangle^j F|\log F|\,dx\,dv
 +\int_0^T\!\!\int R_1\langle v\rangle^j F|\log F|\,dx\,dv\,dt<\infty .
\end{equation}
Here and below $F\log F$ vanishes at zero. We supply the logarithmic
estimate. On the main enlargement of a jet of scale $s$ the Gaussian
profile and transverse weight give $F\le C_T s^{-31}H_0(v)$, where
$H_0(v)=e^{-c|v|^2}(1+|\bar v|^{-q})$ for some $c>0$.
The exponent $31$ suffices since the velocity width is a constant
times $s^{10}$ and the spatial density factor is $O(s^{-1})$.
At each prescribed time the bound passes by a further almost-everywhere
subsequence of the strong $L^1$ convergence. The extra central core is eventually
absent at almost every fixed position. Choose $\delta>0$ so that
$H_0^{1+\delta}$ has all polynomial moments. Where $F>s^{-A}$,
\[
 F\log^+F\le C_\delta s^{A\delta/2} F^{1+\delta}.
\]
Taking $A\delta/2>31(1+\delta)$ bounds this part after integration
in velocity. The remaining positive logarithm costs at most
$A|\log s| R_j$. The negative part is bounded in velocity integral
by $C(R_{j+2}+1)$ using the threshold $e^{-1-|v|^2}$.
Since $R_j\le C_{T,j}(1+(t+s)^{-1})$ there, these bounds cost at most
$C_{T,j}s(1+|\log s|)$ per scale in both terms of
\eqref{eq:jet-entropy-envelope}. Away from main enlargements use the
fixed envelope, and in the Euclidean exterior use the spatial Gaussian
bound as well, taking negative-log threshold $e^{-1-|v|^2-|x|^2}$.

In particular $kF\nu|\log F|$ is integrable. For the positive
logarithm in the gain, put $B=F'F_*'$ and use
\[
 B\log^+ F\le B\log^+ B+B|v_*|^2+F e^{-|v_*|^2}.
\]
For $B>0$ this follows by bounding
$\log^+ (F e^{-|v_*|^2}/B)$ by $F e^{-|v_*|^2}/B$.
After multiplication by the collision kernel, the pre/post exchange
and \eqref{eq:jet-entropy-envelope} control the first term, energy
conservation and the squared moment estimates control the second,
and the third is bounded in integral by a constant times the first
velocity moment. Hence $kP\log^+F$ is integrable.

\paragraph{The chain rule at zero.}
Integrate along flights with
$\Phi_L(z)=\int_0^z\max\{-L,\min\{L,\log r\}\}\,dr$.
The endpoint integrals are bounded by \eqref{eq:jet-entropy-envelope}
and mass, since $|\Phi_L(z)|\le\int_0^z|\log r|\,dr$.
Every term of the integrated identity except
$\int kP\min\{L,\log^-F\}$ is now bounded uniformly in $L$.
Monotone convergence makes this last term finite in the limit,
in particular $kP=0$ almost everywhere on $\{F=0\}$.
Passing also in the tested identity is justified by the same domination,
including the velocity weight for the transport flux. For
$\Phi(z)=z\log z-z$ this gives
\[
 \partial_t\int\Phi(F)\,dv+\nabla_x\cdot\int v\Phi(F)\,dv
 =-\frac{k(t)}4
 \int |(v-v_*)\cdot\omega|\,(F F_*-F' F_*')
      \log\frac{F F_*}{F' F_*'}\,dv\,dv_*\,d\omega .
\]
The last equality uses particle exchange and the elastic substitution.
All four logarithmic terms are integrable under the collision weight by
the estimates just proved, with the usual zero convention. The identity
includes the initial trace and holds after spatial integration between
any two prescribed times. In Euclidean space it transfers to physical
variables by the unit phase Jacobian, the change along flights and the
collision multiplier. On every bounded physical time interval the fluxes
remain integrable by the spatial tails and polynomial velocity estimates.

\subsection{Separation persists at every positive time}
On each closed construction-time interval $[\delta,\tau]$ with
$\delta>0$, all the limiting densities satisfy
\[
 \sup_{t,x}\int_{|v|>R}(1+|v|)F(t,x,v)\,dv\le C_{\delta,\tau}e^{-c R^2}
\]
in the essential sense by O~(5.11), the nonmain bound and the bound
on the remainder. The corresponding integrated tails have the same
estimate by the exterior bound in space. For two such solutions let
$d(t)$ be their $L^1$ distance. For either time direction the
characteristic equation and the change of variables in the gain give
\[
 d(t)\le d(t_0)+C\int_{\min(t,t_0)}^{\max(t,t_0)}
          \big((1+R)d(u)+e^{-c'R^2}\big)\,du .
\]
Indeed the absolute collision difference integrated over phase space
is bounded by a constant times the integral of
$|v-v_*|\,|F-G|(v)(F+G)(v_*)$, using the same position for both
factors. Integrating in the partner velocity and then splitting at
$|v|=R$ gives the claim. If $d(t_0)=0$, Gronwall followed by
$R\to\infty$ gives equality throughout the interval. This also works
at the last construction time $t_1$ in space. Consequently distinct
paths are different at every positive time.

For a Euclidean construction solution $G$ the corresponding physical
solution satisfies
\[
 F(t,x+tv,v)=G(s,x+s(v-ax),v-ax)
 \ \longrightarrow\ G(1/a,v/a,v-ax) \quad\text{in }L^1_{x,v}.
\]
Indeed at the physical position $x+tv$ we have $w=v-ax$ and
$y=(1-as)x+sv=x+s(v-ax)$, so the two terms involving $x$
in this last expression cancel at $s=1/a$. The map
$(x,v)\mapsto(x+s(v-ax),v-ax)$ is the composition of two shears.
Replacing $G(s)$ by $G(1/a)$ costs precisely their $L^1$ distance.
For the latter fixed function continuity under the shears follows
by approximation by continuous compactly supported functions, since
the matrices and their inverses remain bounded.
The last substitution is invertible, so these scattering states
are all distinct.

\subsection{Separation}\label{sec:separation}
We verify that the two endpoint limits can be separated. This step
uses the nonconcentration proof in O~\S10 and the branching result
O~Proposition 11.1. In particular no uniform separation is inferred
merely from a large weighted supremum.

At $\lambda=0$ every limit $F^d$ satisfies the conclusion of
O~Lemma 12.1:
\[
 \frac{F^d(Tt,Tx,v)}{T^{p_\mathrm{c}+1}}\longrightarrow 0
 \quad\text{locally in }L^1\text{ on }
 (0,1)\times\mathbb R^3\times\{\bar v\ne0\}
 \quad(T\downarrow0).
\]
Indeed the extra central component has mass tending to zero on
bounded construction intervals by its main and nonmain estimates.
The remaining majorant is the sum of the original jet bounds, the
optional bath barrier and $Ct^A H$ for the hot part. On a compact
set in these dilated variables a main scale satisfies $s_j\le C T$,
so its Gaussian transverse decay away from the axis absorbs every
power of $T$. The other terms have the required decay by the hole
and arbitrary-power estimates and $A>p_\mathrm{c}+1$.

For the other endpoint consider $T_i\downarrow0$, $b_i,N_i\to\infty$,
$s_{N_i}/T_i\to0$. Let $t_i^*$ be a time of cap contact and set
\[
 r_i=t_i^*+s_{N_i},\quad \ell_i=s_{N_i}/r_i\to\ell,\quad
 U_i=T_i/r_i\to U\in[1,\infty],\quad
 g_i(t,x,v)=\frac{h_i(r_it,r_ix,v)}{T_i^{p_\mathrm{c}} r_i}.
\]
We pass to subsequences throughout. Then
$g_i\le(t+\ell_i)H$ on $[0,U_i]$ and
$\|g_i(1-\ell_i)\|_H=1$. We detail why the limiting linear problem
and the hypotheses of the five-gain argument are unchanged.

\begin{enumerate}
\item The original dilated free cores $A_i$ of O~Lemma 9.2
\emph{exclude} the central component. Its entire dilated contribution
to gain against $H$ is at most $C r_i(\sqrt{s_{N_i}}+o(1))H$
and to frequency at most the same coefficient times
$C\langle v\rangle$. For the old jets, survival along every free
core on scales $s_j/r_i$ in a compact subinterval of $(0,\infty)$
still has loss integral $o(1)$: the new frequency there is bounded,
and $k\le1$. The upper majorants are unchanged. Thus O~\S9.2,
in particular the Jacobian and stripe averaging in O~(9.9), gives
exactly the same two axial velocity atoms $B$ of O~(9.3) after
subselection of the logarithmic phase. The stripe fraction here is $1/4$, independent
of the replacement probability. Only the origin copy can have
a main enlargement or free core on a compact dilated set for
large $i$. Other copies contribute at most the nonmain tails.
\item The mixed cold--hot term and its loss have the bounds in
O~(9.13), using the cap to cancel $(t+\ell_i)^{-1}$.
The extra multiplier $k(r_it)$ tends uniformly to one on bounded
intervals. The source independent of $h$ after rescaling is bounded
by $C_L r_i^{L-1}T_i^{-p_\mathrm{c}}t^{L-1}H$ for arbitrarily large $L$.
The quadratic term has factor $T_i^{p_\mathrm{c}} r_i^2$, and the bath terms
when present have factor $r_i$. Hence the averaging and weak--strong
product proof in O~\S\S9.3--9.5 gives a local weak $L^1$ limit
$0\le g\le(t+\ell)H$ satisfying
\[
 Dg=2P(B,g)-g\nu_B
\]
and the flight formula O~(9.15) on positive compact subintervals
of $(0,U)$. When $\ell>0$ the argument includes zero with trace
$\lambda_\infty\ell\chi(x/\ell,v)$ after taking
$\lambda_i\to\lambda_\infty$.
\item For the upper comparison, drop loss and use $k\le1$.
The error terms above, the original jet remainders of O~Lemma 9.2,
and the central gain bound give
\[
 Dg_i\le2P(A_i,g_i)+o(1)H,\qquad 0\le t\le\min(1,U_i),
\]
uniformly in the sense of flight inequalities, including at contact.
The $A_i$ are exactly the free cores, with the same sheet bounds
and parameter maps as O~Lemma 10.2. For $\ell>0$ a positive
$\lambda_\infty$ gives a surviving nonzero trace. If it vanishes,
the comparison and Gronwall from zero contradict contact, since
$(t+\ell_i)^{-1}$ is bounded.
For $\ell=0$, choose endpoints with $g_i/H\ge1/2$ at time
$1-\ell_i$ in the common full-measure sets of O~\S10.1.
Iterate the upper comparison five times starting at $0<d<1/4$.
As in O~(10.8), all terms except the five-gain integral sum to at most
\[
 (d+\ell_i+o(1))\sum_{j=0}^4(C\log(1/d))^j/j!.
\]
If $g=0$, positivity implies $g_i/H\to0$ in measure locally off
the axis on the open time interval. For fixed $d$, O~Lemma 10.3
removes escaping speeds and endpoints and truncates the parameters
of the remaining integral with arbitrarily small error. In space
the distance to the nearest dilated origin is simply $|x|$ and the
single-origin estimate O~(10.9) is identical. After localization
only the original cores enter the kernel. At an axial limiting
velocity the first two gains vanish by O~Lemma 10.7 and the
remaining three have bounded mass by O~(10.6). At a nonaxial
limiting velocity O~Lemma 10.11 applies with the unchanged
incidence maps and rank estimate. Even when $U=1$, discarding
last input times above $1-\delta$ costs at most
$2(C/d)^5\delta^5/5!$ by ordering, as in O~(10.21).
Hence the residual tends to zero for every such subsequence.
Sending $i\to\infty$ and then $d\downarrow0$ contradicts
the lower bound at the endpoints. This proves $g\ne0$.
\end{enumerate}

O~Proposition 11.1 now forces $U<\infty$, since it concerns precisely
this limiting linear equation, its positive flight formula and the cap.
If at arbitrarily small horizons an endpoint limit coincided with a
fixed dormant limit through that horizon, one could choose one finite
endpoint approximation per such horizon with
$F_i(T_i t,T_i x,v)/T_i^{p_\mathrm{c}+1}\to0$ locally in $L^1$ off the axis.
Indeed at each fixed horizon test against the first $i$ nonnegative
smooth majorants of a compact exhaustion of the above open set,
requiring integral errors at most $1/i$ and $s_{N_i}<T_i/i$,
as in O~(12.1). But $r_i/T_i\to1/U>0$ and $0\le h_i\le F_i$.
Changing dilations on any interior compact set away from the axis
bounds its $g_i$ integral by a bounded factor $(T_i/r_i)^5$ times
a vanishing integral. This contradicts $g\ne0$ since the axis is
null. The dormant sequence is independent of $T$ at $\lambda=0$.
Fix a common subsequence giving one dormant limit, then a sufficiently
small fixed $T$, and extract the other endpoint. They are distinct.

\subsection{Taking the entire interval}
Choose the jet indices increasing and the cutoffs large enough at
each index for Section~\ref{sec:regular-approximation} to give
uniform errors tending to zero on the required bounded intervals.
This choice can precede selection because the bounds at fixed $N$
are independent of the cutoff and of the selected parameters.
Use construction time $t_1$ in space and successively longer
intervals on the torus. The preceding extraction and separation work
for these choices. At each finite index the image of the closed seed
interval is compact and connected for locally uniform $L^1$ convergence
of the density paths, by continuous dependence and the integrable
tails. In space transform the paths by \eqref{eq:shear}. Every
sequence from these images with increasing indices has a convergent
subsequence by Sections~\ref{sec:compact} and~\ref{sec:gas-strong}. Thus their union has compact
closure, and a subsequence of images converges in Hausdorff distance
to a compact connected set $\mathcal K$. Connectedness follows since
two disjoint compact pieces would have disjoint open neighborhoods
eventually covering and both meeting each image. Both distinct
endpoint limits lie in $\mathcal K$. Every element has the asserted
entropy and conservation properties.

In particular for each increasing physical time horizon $m$ one
can take an index sufficiently far along this subsequence and
finitely many parameters to approximate a finite $1/m$-net in
$\mathcal K$ to within $1/m$ on $[0,m]$ in bounded Lipschitz distance.
Use a common mollifier as below, shrinking its radius at each step to
preserve convergence of the endpoint data in $L^1$ and entropy for
$\theta=0,1$. Those two data are uniformly bounded on a common compact
set at each fixed truncation and the mixing is affine. Only the
parameters from the small selected interval require solution estimates.
Reindexing, this gives the regular families used in the particle
arguments below.

\section{Regular approximation with a common smoothing scale}
\label{sec:regular-approximation}
Work on a torus or in Euclidean space in dimension three. Write
$D=\partial_s+w\cdot\nabla_y$ and use the full absolute-value sphere
kernel of OpenAI, \emph{Nonuniqueness with local conservation for the
hard-sphere Boltzmann equation}, (1.1). Write $Q_b(f,f)=P_b(f,f)-f\nu_b(f)$
for their cutoff (2.2), with $b=\infty$ denoting the full kernel.
We allow a continuous scalar factor $0\le k(s)\le1$ multiplying $Q_b$.
All constants in this section may depend on the fixed jet truncation
$N$ and on the fixed finite time interval $[0,S]$.

\paragraph{Approximation statement.}
Let $F_b$ be any of the selected finite solutions of $DF_b=kQ_b(F_b,F_b)$
with the bound
\[
 0\le F_b\le C_N H,\qquad
 H(w)=e^{-|w|^2}\langle w\rangle^{-m}(1+|\bar w|^{-q}),\qquad
 \langle w\rangle=(1+|w|^2)^{1/2},
\]
where $\bar w$ is the transverse two-vector, $1<q<2$, and $m=100$.
Assume the bound holds uniformly over the cutoffs and selected seeds under
consideration. At fixed $N$ the initial profiles are uniformly bounded,
supported in a common compact set, and uniformly smooth up to finitely many
fixed spatial and velocity masks taken separately. It suffices that their
boundaries have measure zero. These properties hold for the truncated jets,
the optional cut-off bath and bounded multiples of the smooth seed.
They also hold for the central packet below, whose velocity width is
positive for each fixed $N$. Its derivative bounds may depend on $N$.

For all sufficiently large $b$ and sufficiently small $\epsilon>0$ there is a
nonnegative regular solution $f$ of $Df=kQ_\infty(f,f)$ on $[0,S]$
starting from the convolution of $F_b(0)$ with a fixed nonnegative smooth
unit-mass phase space mollifier of radius $\epsilon$. For any fixed
$\ell\ge0$,
\[
 \sup_{s\le S}\int \langle w\rangle^\ell |f(s)-F_b(s)|\,dy\,dw
       \longrightarrow 0 \quad (b\to\infty,\ \epsilon\downarrow0).
\]
The convergence is uniform over the selected family at fixed $N$, even
if the seed depends on $b$. Both $f$ and $F_b$ have a common velocity
Gaussian bound. In Euclidean space they have the stronger bound
\[
  C\exp\{-c(|w|^2+|y-sw|^2)\}\qquad (c>0).
\]
The data of $f$ are smooth and compactly supported. Its spatial and
velocity derivatives are continuous, and along every flight the equation
holds classically.

\paragraph{Removing the axial singularity.}
Use $G_\beta(w)=e^{-\beta|w|^2}$, $0<\beta<1$. By the plane formula
(3.1) in the cited paper, energy conservation on the collision plane gives
\[
 \frac{P_\infty(H,G_\beta)(w)}{G_\beta(w)}
 \le \frac{2\pi}{\beta}
 \int \frac{e^{-(1-\beta)|p|^2}(1+|\bar p|^{-q})}{|w-p|}\,dp
 \le C_\beta .
\]
Indeed the remaining Gaussian on the plane is
$e^{-\beta|p+\xi-w|^2}$ in the second incoming velocity $\xi$.
The integral of the numerator on any radius-$r$ ball, $0<r\le1$,
is $O(r^{3-q})$ by transverse rearrangement. Dyadic summation gives
the bound. Dropping the loss, the mild inequality is bounded by free
transport of the datum plus the positive Volterra operator with integrand
$C_N P_\infty(H,\cdot)$. The linear operator in the integrand is bounded in both weighted
supremum norms with weights $G_\beta$ and $H$, the latter by Lemma 3.7
of the same paper. Iterate the inequality. The remainder tends to zero in
the $H$ norm by the factorial bound on ordered time simplices, and the
series of initial terms is bounded by $C G_\beta$. This proves the
velocity bound without presupposing a nonsingular norm.

\paragraph{Perturbing the datum and the collision cutoff.}
Use $J=G_\gamma\langle w\rangle^{-m}$ with $0<\gamma<\beta$ and
$\|u\|_J=\operatorname*{ess\,sup}_{y,w}|u|/J$. Uniformly in $b'$,
\[
 P_{b'}(J,J)\le C J,\qquad
 |\nu_{b'}(u)(w)|\le C\langle w\rangle\|u\|_J .
\]
By symmetry and energy conservation one may bound the gain by twice the integral
where $|\xi|\ge |w|/2$, dropping that restriction after canceling the output
polynomial against the one at $\xi$. The plane integral as above leaves
a constant times $\int\langle p\rangle^{-m}|w-p|^{-1}\,dp$, uniformly
bounded. For $b'\ge b$ the two kernels differ only at relative speeds
exceeding $b$. The incoming energy is then at least $b^2/2$.
Reserving part of $\beta-\gamma$ for this tail and part for the
polynomial gives
\[
 \|(Q_{b'}-Q_b)(F_b,F_b)\|_J\le C e^{-c b^2}.
\]
For the loss use the same energy bound on the pair $(w,p)$ and absorb the
linear relative speed in the spare Gaussian.

Let $d_\epsilon$ be the absolute initial mollification error and put
$E(s,y,w)=d_\epsilon(y-sw,w)$. This function is bounded on a fixed
velocity ball and vanishes outside it. For every $\tau>0$,
\[
 \sup_{\tau\le s\le S,\,y}\int E(s,y,p)\,dp=o_\tau(1)
 \quad(\epsilon\downarrow0).
\]
Away from shrinking boundary neighborhoods the initial error tends
uniformly to zero. A velocity boundary neighborhood has small volume,
and for a spatial one use $p\mapsto y-sp$, with inverse Jacobian at
most $\tau^{-3}$ and a uniformly bounded number of wraps on the torus.
Consequently, with $a_\epsilon(s)=\operatorname*{ess\,sup}_y\int E(s,y,p)\,dp$,
\[
 \|P_{b'}(E,J)\|_J
 \le C\operatorname*{ess\,sup}_{y,w}\int\frac{E(s,y,p)}{|w-p|}\,dp
 \le C a_\epsilon(s)^{2/3}.
\]
Here $\langle w\rangle\le C\langle p\rangle\langle\xi\rangle$,
$p$ stays bounded, and the last estimate splits at radius
$a_\epsilon(s)^{1/3}$. Also
$\|F_b\nu_{b'}(E)\|_J\le C a_\epsilon(s)$. These two errors are
uniformly bounded near time zero and tend to zero in time integral.

For finite $b'\ge b$ start $f_{b'}$ at the mollified datum.
Finite-cutoff local existence in the $J$ norm follows by Picard iteration
in free coordinates, since the cutoff frequency is bounded there.
For positivity use the equivalent contracting iteration which evaluates
the gain and frequency on the preceding iterate and solves the resulting
linear damped equation. In the difference
equation retain $k\nu_{b'}(f_{b'})$ as damping, so the other loss is the
frequency of the difference multiplied by $F_b$. Define
\[
 R(s)=\|(|f_{b'}(s)-F_b(s)|-E(s))_+\|_J .
\]
The gain difference is bounded by
$2P_{b'}(F_b,E+RJ)+P_{b'}(E+RJ,E+RJ)$.
Using $E\le C J$ and the preceding bounds along flights from time zero gives
\[
 R(s)\le C\int_0^s
   \big(e^{-cb^2}+a_\epsilon(u)^{2/3}+a_\epsilon(u)+R(u)+R(u)^2\big)\,du .
\]
The scalar majorant stays below one and tends uniformly to zero by
Gronwall on its interval below one. This bounds the $J$ norm and
continues every such solution to $S$. Neither the lower bound on $b$
nor the upper bound on $\epsilon$ depends on $b'$ or the chosen seed. In particular the cutoff used for selection can
be fixed sufficiently large at each $N$. The same initial seed is then used for the comparison with every
larger cutoff, without imposing any selection condition on the new solutions.

\paragraph{Regularity and passage to the full kernel.}
The preceding argument with zero initial difference, using a strictly
smaller Gaussian exponent in $J$, makes the family $f_{b'}$ Cauchy
uniformly in that norm as $b'\to\infty$. Indeed the bound already obtained
provides a common strictly stronger Gaussian for the reference solution
and the tail error is exponentially small in the smaller cutoff.
The full equation follows by dominated convergence along flights.
For the smooth approximants the velocity bounds and the Cauchy estimates
hold pointwise by continuity.
For clarity, at each finite cutoff smooth initial data propagate
continuous spatial and velocity derivatives. The collision operators
commute with simultaneous translations of both inputs in position or
velocity, so their differentiation uses the product rule without
differentiating the cutoff. Commuting one velocity derivative through
$D$ adds a spatial derivative. In the equation for any first derivative
$u$, retain $k\nu_{b'}(f_{b'})u$ on the left. The remaining collision
terms are $k(2P_{b'}(f_{b'},u)-f_{b'}\nu_{b'}(u))$. Their norms are
bounded by $C\|u\|_{J'}$ for a weight $J'$ with smaller exponent.
This calculation is justified at finite cutoff by differentiating the
local free-coordinate Picard iteration in the norm including first
derivatives, then using the estimate to continue. Repetition with
strictly decreasing positive exponents bounds higher derivatives,
since lower-order products have a spare Gaussian. The constants may
depend on the mollifier radius. On each compact phase box the
bounds on two derivatives give a uniform spatial and velocity
Lipschitz estimate for the first derivatives. Their differentiated
flight equations bound their time increments by $C|s-s'|$ along
flights in a larger box, all the way to $0$ and $S$ by integration.
The transport displacement also costs $O(|s-s'|)$ there. Thus
compactness on closed boxes times $[0,S]$ supplies continuous
limits of the derivatives. Integrating on coordinate segments
identifies them as the derivatives of $f$ at every time including
the endpoints. The full collision integral is continuous on the
closed strip by Gaussian domination on bounded output sets.
In particular the integral identity on a flight between $s$ and $s+h$
has a continuous integrand and holds also at the endpoints by
continuity. Division by $h$ from the available side gives the
required one-sided derivatives.

\paragraph{Euclidean localization.}
Take a smaller positive exponent $\gamma_0$ and denote by $J_0$ the
corresponding polynomially weighted Gaussian. The preceding velocity
bound gives $F_b,f_{b'}\le B J_0$, increasing $B$ if necessary. Write
\[
 L_\delta(s,y,w)=J_0(w)e^{-\delta|y-sw|^2}.
\]
For fixed $N,S$ the preceding $B$ is independent of the seed,
$b'\ge b\ge b_*(N,S)$ and $0<\epsilon\le\epsilon_*(N,S)$.
Indeed only the common initial bounds, masks and $C_N$ enter the
inequality for $R$. To prescribe smaller approximation errors,
increase $b_*$ and decrease $\epsilon_*$ after fixing $N,S$.
For a common support radius $R_0$ in position take
$\delta=\log(2)/(1+R_0^2)$, giving the initial bound $2B L_\delta$. This weight is constant along flights. At fixed $(s,y)$
the sum of $|y-sw|^2$ over both particles is a collision invariant,
so $P_{b'}(L_\delta,L_\delta)\le C L_\delta$ with $C$ independent of
$\delta$. On a time step of length $1/(4CB)$ the scalar gain majorant
starting at $2B$ stays at most $4B$. This comparison holds in the
localized norm by local existence there and uniqueness in the velocity
norm at finite cutoff. At the endpoint interpolate the bound $4B L_\delta$
with $B J_0$ to recover $2B L_{\delta/2}$. Finitely many steps leave a
positive exponent, uniformly in both cutoffs and the smoothing scale.
Pass to the limit to obtain the claimed bound for $f$.
On compact sets the integrated difference tends to zero by the estimate
for $R$ and the initial $L^1$ mollification error transported freely.
The Gaussian tails now give the assertion in every polynomially weighted
$L^1$, uniformly in time.

\paragraph{Common positions and a central packet.}
Choose a nonnegative smooth spatial profile $\rho$ compactly supported
in the open ball of radius $1/4$, and smooth compactly supported
probability densities $J_\mathrm{c},J_\mathrm{h}$ in velocity. Write
$J_\mathrm{c}=J$ from \eqref{eq:packet}, $J_\mathrm{h}=J_h$,
$r=s_N$, $d=d_0r^{10}$, $C_d(w)=d^{-3}J_\mathrm{c}(w/d)$, and
$m_T=T^{p_\mathrm{c}}$, $\theta=\lambda m_T\sqrt r\in[0,1]$. An admissible central packet at
time zero is
\[
 A_\theta(y,w)=\sqrt r\,\rho(y/r)
       \big((1-\theta)C_d(w)+\theta J_\mathrm{h}(w)\big).
\]
Its hot component is exactly the seed with coefficient $\lambda m_T r$
and profile $\chi(y,w)=\rho(y)J_\mathrm{h}(w)$. Periodize in $y$ on the torus.
Take a common product mollifier $\eta_\epsilon(y)\zeta_\epsilon(w)$
with factors of mass one supported in balls of radius $\epsilon/2$.
The resulting packet is exactly
\[
 \sqrt r\,(\eta_\epsilon * \rho(\cdot/r))(y)
 \big((1-\theta)(\zeta_\epsilon*C_d)(w)
               +\theta(\zeta_\epsilon*J_\mathrm{h})(w)\big).
\]
Thus the whole smoothed datum depends affinely on $\theta$, with the
same spatial marginal and total mass for every parameter. One can impose
$\epsilon<d$ as well. For a nonproduct seed replace $\rho$ by its spatial
marginal obtained by integrating over velocity and use the conditional hot velocity law of the smoothed seed
at each position where the smoothed spatial marginal is positive.
This leaves the replacement probability $\theta$ unchanged.

A seed initially supported inside $|y|<s_N/4$ remains in $|y|<s_N/2$
after smoothing at radius less than $s_N/4$. The jets initially have
$|\bar y|>s_N$ in their respective copies and the optional bath has a
fixed hole, so there is a positive gap from the smoothed seed.
Consequently initial exclusion, which depends only on positions,
preserves equality of the joint laws of positions and particle number.
At any fixed allowable particle number the velocities given the positions
remain conditionally independent under the product law with exclusion.
Within the central packet each may be drawn by an independent Bernoulli
replacement with probability $\theta$. The initial shear below adds
$ay$ to the conditional velocities and preserves this statement. The
initial mass is unchanged and the entropy error tends to zero uniformly
over the bounded seed parameters at fixed $N$ by boundedness on a
compact set and uniform continuity of $r\log r$ there, including zero.

\paragraph{Consequences for the kinetic limit.}
For $k(s)=(1-as)^2$, $0\le s\le1/a$, the inverse change is
\[
 s=t/(1+at),\qquad y=x/(1+at),\qquad w=(1+at)v-ax.
\]
The map at each time has unit Jacobian. Along a physical free flight
$w$ is fixed and $ds/dt=(1+at)^{-2}$. The relative-speed factor and
the velocity volume element contribute $(1+at)^{-4}$, giving
the ordinary full equation. With $z=y-sw=x-tv$ one has $v=w+az$,
so the joint Gaussian gives a physical velocity Gaussian uniform in
$t$, and spatial Gaussian decay on every bounded physical interval.
The initial data after this shear are still smooth and compactly supported.
The physical spatial derivative is obtained by applying
$(1-as)\nabla_y-a\nabla_w$ to the regular solution, hence is continuous.
The weighted $L^1$ approximation also transfers to physical variables,
by the unit Jacobian and the joint Gaussian bound. For the unweighted
estimate no tail comparison is needed.

\section{From regular approximations to Newtonian particles}
\label{sec:particles}

We give a transfer argument on $X=\mathbb T^3$ (volume one) or $\mathbb R^3$.
Write $Z=X\times\mathbb R^3$, $z=(x,v)$, and $dz=dx\,dv$.
We use the kinetic convention with kernel $|(v-v_*)\cdot\omega|$ on the whole unit sphere.
For hard spheres of diameter $\varepsilon$ put
\[
 M=2\varepsilon^{-2},\qquad
 L_t=M^{-1}\sum_{i=1}^{N}\delta_{(x_i(t),v_i(t))}.
\]
Here $N$ is random and conserved. Choose post-collisional velocities at collisions.
The factorial measure of order $r$ is the expectation of the sum of the point masses
of all ordered $r$-tuples of distinct particles. We write $\rho^{(r)}$ for this
measure divided by $M^r$. We use the bounded Lipschitz metric $d$ on finite
nonnegative measures, with tests of supremum norm and Lipschitz constant at most one.
Distances on trajectories are measured by
\[
 d_*(u,w)=\sum_{j\ge1}2^{-j}\min\{1,\sup_{0\le t\le j}d(u_t,w_t)\}.
\]
All comparisons with continuous paths are measurable by testing on rational times
and the interval endpoints. Equivalently one can state our convergence using
couplings with continuous limiting paths in which the displayed distance tends
to zero in probability. The particle paths themselves may have jumps.

\subsection{The regular input and uniformity in time}
Fix a nonnegative smooth compactly supported datum $f$ with mass $a>0$.
Assume its solution $F$ on $[0,T]$ is nonnegative, is differentiable along
flights with derivative given by the finite collision integral (one-sided
at the time endpoints), has $F,\nabla_x F$ jointly continuous and satisfies
$F(t,x,v)\le C e^{-\beta |v|^2}$ for some $\beta>0$. These are the
regular solutions supplied by the preceding approximation argument.
First use the ordinary
grand canonical hard-sphere law $G_f$, namely the Poisson law of intensity
$Mf\,dz$ conditioned on pairwise spatial distances at least $\varepsilon$.
Its rescaled $r$-particle density is bounded above by $f^{\otimes r}$:
insertion of fixed particles forbids configurations in the remaining
partition function. At admissible tuples the quotient by $f^{\otimes r}$
where defined is the probability under $G_f$ that the forbidden balls are
empty. Its deficit is at most $C_f rM\varepsilon^3$ by the one-point bound.
In particular $N/M\to a$ in probability, and the initial law is absolutely
continuous in every fixed number sector. We work on the full-measure set
of the elastic flow with isolated binary collisions on bounded intervals,
using the volume-preservation assertions in Proposition 1.2 of each of
the two references below. Their incoming convention at contact and our
outgoing representative agree almost surely at each deterministic time:
the contact set has zero volume in each sector and the laws have densities.

For clarity, periodic dynamics only require local finiteness of
collisions. Fix the number, diameter below $1/4$, total energy bound
and time horizon. Up to the first possible accumulation, regular
finite collision histories preserve volume on each branch and are
injective together by time reversal. This is the finite-collision
change of variables of \cite[Appendix~A]{space}, local in Euclidean
charts, with lattice translations of unit Jacobian. The exceptional
grazing and simultaneous contacts at a finite step have zero measure
by the same charts. If collisions accumulated, the interval from
the last strictly preceding mesh point of spacing $h$ to the
accumulation time would contain contacts of two distinct pairs:
an isolated pair separates after a regular contact and at bounded
speed takes a uniformly positive time to meet any other image.
At the mesh point both pairs would be within $C h$ of contact.
This set has volume $O(h^2)$, also for pairs sharing a label by
fixing that label first and integrating the two other positions in
shells. Summing the preimage bounds over the finitely many pairs and
$O(1/h)$ mesh points, then letting $h$ tend to zero, proves the
claim. This requires no uniform collision bound in the number of
particles.

For the torus use Deng, Hani and Ma, \emph{Hilbert's sixth problem:
derivation of fluid equations via Boltzmann's kinetic theory},
arXiv:2503.01800, Definition 1.3 and Theorem 1, with their $\alpha=2a$
and probability density $f/a$. Their positive-part convention gives
exactly half our collision integral by reflection of the normal.
Their correlation functions are our $\rho^{(r)}$ divided by $a^r$.
In detail choose $0<2\beta'<\beta$ with $\beta$ the exponent
in the regular bound above. For this fixed profile and $T$, take $A$
larger than $C/a$ and
$a^{-1}\|e^{2\beta'|v|^2}\nabla_x f\|_\infty$, finite by smooth
compact support. This verifies their (1.17) with exponent $\beta'$.
The left side of (1.16) is then the fixed number
$\max(1,2a)\max(1,A)\max(1,T)$, while
$(\log|\log\varepsilon|)^{1/2}$ tends to infinity. The torus
rotation is undone simultaneously in positions and velocities.
For the historical numbering in the periodic paper's reference [26]
one may consult \href{https://arxiv.org/abs/2408.07818v2}{version 2}
of the Euclidean paper (for instance its Definition 10.1 and
Proposition 10.2 on the cutting algorithm). For the separate
whole-space limit below we use the updated version 4.

For Euclidean space use Deng, Hani and Ma, \emph{Long time derivation of
the Boltzmann equation from hard sphere dynamics}, arXiv:2408.07818v4,
Theorem 1. The characteristic and continuity hypotheses above persist
under the following scaling.
To use its normalized statement exactly, set $c=\sqrt{2a}$ and pass to
$y=x/c$, $s'=t/c$, unchanged velocities and diameter $\varepsilon/c$.
The probability density $2cF(cs',cy,v)$ has mass $2a/c^2=1$.
The flight derivative gains a factor $2c^2$, and replacing the
absolute kernel by the positive part supplies another factor of two.
The resulting $4c^2$ is exactly the factor in the quadratic term,
so this density solves their unit-coefficient equation.
Its initial product intensity with their factor
$(\varepsilon/c)^{-2}$ is the image of $Mf\,dz$. The transformed time horizon is $T/c$ and the density is
bounded by $2cC e^{-\beta|v|^2}$ there, giving (1.16) for
$2\beta'<\beta$. Its initial spatial derivative is
$2c^2(\nabla_x f)(cy,v)$. In (1.15) each weighted supremum
over a ball of radius $\sqrt{d}$ centered at an integer lattice point is finite
for both the initial density and that derivative. Only finitely
many of the balls meet the compact spatial support, proving (1.17).
The flight equation and spatial derivatives extend continuously
to both endpoint sections by the same constant rescaling. Returning to the original
variables gives the same conclusion as on the torus. In both cases the
excluded diagonal in the product term has vanishing mass at any fixed time.
Thus the first two factorial moments and the diagonal term
$M^{-1}\int\phi^2\,d\rho^{(1)}$ give
\[
 L_t(\phi)\longrightarrow \int_Z\phi F(t)\,dz
 \quad\text{in probability for each bounded continuous $\phi$ and fixed $t$.}
\]
At fixed times this is convergence for $d$, by tightness of the first
moments and finite test nets on compacts.

\paragraph{A bound on the number of particles involved in collisions.}
Fix a horizon $T$. Restrict to $N\le B M$ for fixed $B>a+1$. At all
times the total squared speed is at most $C_f BM$ by energy conservation.
In Euclidean space $\sum_i|x_i(t)|^2\le C_{f,T}N$ by free flight,
Cauchy--Schwarz in time, and conservation of the total squared speed.
At the beginning of any deterministic subinterval of $[0,T]$, the unnormalized restricted
law in each labeled sector has density bounded by
\[
 \exp(C_{f,T,B}M)\prod_{i=1}^N w(x_i)\varphi(v_i)
\]
on the same energy cutoff. Here $w$ is the uniform probability density on
the torus or a fixed Gaussian probability density in space, and $\varphi$
is a fixed Gaussian probability density in velocity. Indeed the density
before evolution is bounded by $(M\|f\|_\infty)^N/N!$ since the grand
partition function includes the empty configuration. The elastic flow
preserves volume, and the stated moment bounds permit division by the
Gaussian factors. Labels in this calculation are uniformly randomized.

Consider a time interval of length at most $\delta$. On its labels run the
graph which starts empty and acquires an edge for each colliding pair.
A merger joins previously distinct components. For the above product
probability on the energy cutoff, the probability of at least $\ell$
mergers is bounded by
\begin{equation}\label{eq:gas-mergers}
 \frac{(C_{f,B}\varepsilon^2 M^2\delta)^\ell}{\ell!}.
\end{equation}
We give the change of variables, including the treatment of intervening
collisions. Fix the initial velocities and the ordered list of the first
$\ell$ directed merging pairs, using increasing labels within each pair.
They form a forest. Choose one root label for each final component.
Use its initial position and the initial position differences across the
forest edges as coordinates. This is a determinant-one change of variables,
also modulo the period lattice. Bound the nonroot position densities by
$\|w\|_\infty^\ell$ and integrate the remaining root densities to one.

Once the earlier differences have been chosen, the two components just
before a proposed merger evolve internally, each up to a spatial translation.
The histories include all intervening internal collisions. Their internal
motions are independent of the new difference and the as yet unused
differences. Up to this time they can be computed as isolated systems
from time zero on the labels in each component: by definition of the
components no particle in either has yet hit an exterior label.
For the nominated endpoints write $D(t)$ for the difference of their
displacements from their initial positions in these isolated motions.
The new initial difference must equal
$\varepsilon\omega-D(t)$ at contact, modulo the lattice when appropriate.
Its volume element is bounded in the image formula by
\[
 \varepsilon^2 |(v_i(t-)-v_j(t-))\cdot\omega|\,dt\,d\omega .
\]
This follows on each linear flight by the ordinary area formula, counting
all preimages. One can first retain only valid histories with the indicated
first mergers, so the earlier contact times are fixed by the earlier
differences. Removing exclusions about future contacts only enlarges the
bound. Equivalently, apply the triangular changes backwards from the last
merger, always keeping the set of viable prefixes. Grazing, simultaneous
and singular histories were excluded in the original volume integral.

Only prefixes with all isolated motions regular up to the proposed next
time can contribute. Earlier singularities make the extension inadmissible,
since every component must follow its isolated motion until that time.
On these prefixes the isolated component motions jointly preserve the
total energy. The sum over eligible pairs of the
integrated normal speed is at most
$C N\sum_i |v_i(t-)|\le C_{f,B}M^2$.
This bound holds independently of all previous choices. Iteration over
the ordered time simplex now gives \eqref{eq:gas-mergers}.
A component of size $k\ge2$ has used $k-1$ mergers, so the number of
particles that have collided is at most twice the merger count.
For every $\eta>0$, put $\ell=\lceil\eta M/2\rceil$. Multiplying
\eqref{eq:gas-mergers} by the density bound, summing over $N\le BM$
and over a mesh of at most $1+T/\delta$ intervals gives a probability
tending to zero for all sufficiently small fixed $\delta$, since
$\ell!\ge(\ell/e)^\ell$ and $\varepsilon^2 M=2$.
The complement of the number cutoff has vanishing probability.

On the event just proved, the oscillation in $d$ over each mesh interval
is at most $C_{f,B}\delta+2\eta$: the unaffected particles move by free
flight and all other tests are bounded by one. Using convergence at
the finitely many mesh times and continuity of the regular kinetic path gives
\begin{equation}\label{eq:gas-unif}
  \sup_{0\le t\le T}d(L_t,F(t)\,dz)\longrightarrow0
  \qquad\text{in $G_f$-probability.}
\end{equation}

\subsection{Matching many moments of a small parameter}
\label{sec:small-parameter}
Suppose $p_i\in[0,\eta]$, $\eta\downarrow0$.
Take integers $K\to\infty$ with $K^2\eta\to0$ and nodes
$r_j=j^2/K^2$ for $0\le j\le K$. For their Lagrange polynomials $\ell_j$,
and $0\le x\le K^{-2}$,
\[
 |\ell_0(x)-1|\le 2xK^2,\qquad
 |\ell_j(x)|\le \frac{xK^2}{j^2}
  \prod_{\substack{1\le l\le K\\l\ne j}}\frac{l^2}{|l^2-j^2|}
 = \frac{xK^2}{j^2}\,\frac{2(K!)^2}{(K-j)!(K+j)!}
 \le \frac{2xK^2}{j^2}\quad(j\ge1).
\]
Indeed all factors $1-x/r_l$ with $l\ge1$ lie in $[0,1]$.
Set $b_j(p)=\ell_j(p)-\ell_j(0)$,
$a_j=\sup_{0\le p\le\eta} b_j(p)\ge0$ and $A_*=\sum_j a_j=O(\eta K^2)$.
Then
\begin{equation}\label{eq:gas-correction}
 \nu_i=
 \frac{\delta_{p_i}+\sum_{j=0}^K (a_j-b_j(p_i))\delta_{r_j}}{1+A_*}
\end{equation}
is a probability measure, since $\sum_j\ell_j=1$.
For every polynomial $P$ of degree at most $K$,
\[
 \int P\,d\nu_i=
 \frac{P(0)+\sum_{j=0}^K a_jP(r_j)}{1+A_*}.
\]
Thus these moments are identical while the probability of leaving the
intended parameter is at most $A_*$, uniformly even over a continuum of indices.

\paragraph{Choosing the limiting law.}
If a finite family of kinetic paths approximates a compact family
$\mathcal K$ in $d_*$ with error tending to zero (paths on $[0,m]$ can be
continued constantly), choose for each $u\in\mathcal K$ a nearest index
with ties broken in a fixed order. This is Borel. Sample $u$ with any given
law on $\mathcal K$ and use the particles with the indicated index. Uniform
convergence in probability to the indicated paths gives the asserted
coupling in $d_*$. Common low order marginals pass unchanged to every
mixture. No measurable choice of an inverse kinetic parametrization is needed.

\section{A common deterministic particle count and common positions}
\label{sec:fixed-gas}

At level $m$ suppose the initial densities are
\[
 f_{m,p}=(1-p)f_{m,0}+p f_{m,1},\qquad 0\le p\le1,\qquad
 \int f_{m,0}(x,v)\,dv=\int f_{m,1}(x,v)\,dv=b_m(x).
\]
Both endpoints are nonnegative, bounded at each level, and supported in a
common fixed compact subset of phase space. They converge in $L^1$ to $f_0$
and their integrals of $f\log f$ converge to the corresponding finite integral
for $f_0$. Let $a_m=\int b_m\to a>0$, and set $g_{m,p}=f_{m,p}/a_m$,
$g_0=f_0/a$. Only a finite set of parameters $p_i\in[0,\eta_m]$ with
$\eta_m\to0$ need have regular evolutions $F_{m,i}$ through time $m$.
Assume the hypotheses of the regular input above for each of these.
The probabilities $p$ used solely for moment correction need no kinetic
existence theorem.

The assumptions on entropy include the following example. In a spatial
region disjoint from the background, add a component of mass $O(s^{7/2})$
and density bounded above by a power of $1/s$ with $s\downarrow0$.
Its positive entropy part is $O(s^{7/2}|\log s|)$ and the negative part
tends to zero by Cauchy--Schwarz and $|x\log x|\le C\sqrt{x}$ on $[0,1]$.
Both estimates apply equally to a normalized velocity density of width
$s^{10}$ and to a bounded velocity profile with the same spatial mass.
Uniform convergence of entropy for their mixtures follows either from these
bounds or from convexity and lower semicontinuity on the common compact set.
Taking $\eta_m=O(\sqrt{s})$ allows every $K_m=o(s^{-1/4})$ tending to infinity
in \eqref{eq:gas-correction}.

\paragraph{Choosing the count simultaneously.}
Fix $m$ first. All the grand canonical laws $G_{f_{m,p}}$ have exactly the
same joint law of the count and all positions, since exclusion refers only
to positions and the velocity integrals agree. In particular their count
law $\pi$ satisfies $N/M\to a_m$ in probability as $\varepsilon\downarrow0$.
For regular index $i$, let $E_i$ be the event that
$\sup_{0\le t\le m}d(L_t,F_{m,i}(t)\,dz)>1/m$. Then
\[
 \sum_n\pi(n)\left(
 \mathbf{1}_{\{|n/M-a_m|>1/m\}}
 +\sum_i G_{f_{m,p_i}}(E_i\mid N=n)\right)\longrightarrow0.
\]
Indeed the sum over $i$ is finite at this fixed level, so this follows from
\eqref{eq:gas-unif}. For all sufficiently small $\varepsilon$ there is a
single $n$ of positive probability making the parenthesis smaller than $1/m$.
Choose a sequence of such diameters $\varepsilon_m\downarrow0$ and one such
$n_m$ at each level, with $n_m$ strictly increasing. Then
$n_m\varepsilon_m^2\to 2a$. All the labels and all the corrected laws below
use this same deterministic $n_m$. This is a selection along a sequence of
particle numbers. It does not assert the estimates after conditioning on an
arbitrarily prescribed atypical count.

\paragraph{The conditional law.}
Write $n=n_m$ and $\varepsilon=\varepsilon_m$. Draw $n$ positions independently
from $b_m/a_m$, conditioned on their mutual distances being at least
$\varepsilon$. Given the positions and a fixed $p$, draw independent velocities
with densities
\[
 k_{m,p}(x,v)=f_{m,p}(x,v)/b_m(x)\quad\text{where } b_m(x)>0.
\]
Use one common probability density at the other positions. Denote this law
of the labeled initial configuration by $C_{m,p}$. For $p=p_i$ it is exactly
the grand canonical law just conditioned on $N=n_m$ with uniform labels.
Thus before the correction, conditional independence of all velocities
and approximation of the desired path hold simultaneously.

Now sample a single $p$ with law $\nu_i$ from \eqref{eq:gas-correction},
independently of the positions, and use the same experiment. Call the law
$P_{m,i}$. For \emph{every} position vector the conditional density of the
velocities of any $r\le K_m$ designated labels is the integral of
$\prod_{j=1}^r k_{m,p}(x_{i_j},v_j)$ against $\nu_i$. Its integrand is a
polynomial in $p$ of degree at most $r$. Thus all these conditional laws
are exactly independent of the selected branch, including at every finite
level. They remain common if the indices are mixed arbitrarily.
The corrected velocity law need not be a product. Its total variation
distance to the corresponding conditionally independent preparation is
at most $A_*$ uniformly in the position vector. In particular under
$P_{m,i}$ the bad event $E_i$ has probability at most $1/m+A_*$.
Replacing $L_t$ by the empirical probability $n^{-1}\sum_j\delta_{z_j(t)}$
normalizes the limiting path by $1/a$.

\paragraph{A common experiment with the exterior fixed.}
Suppose the two profiles agree outside a spatial ball $B_m$ of radius
tending to zero. The environment $\mathcal E_m$ consists of \emph{all}
positions and the velocities of all labels outside $B_m$. Its law is
common to all indices and all parameters, including the correction nodes.
In particular conditioning on this environment leaves the mixing weights
unchanged. Write $J_m$ for the number of labels in the ball.
The one-position bound proved below gives
\[
 \mathbb E[J_m/n]\le(1+o(1))\int_{B_m} b_m/a_m\longrightarrow0
\]
by $L^1$ convergence and absolute continuity. By the simultaneous choice
of $n_m$,
\[
 \mathbb E\left[\sum_i C_{m,p_i}(E_i\mid\mathcal E_m)\right]<1/m .
\]
Markov's inequality thus gives a common set of environments of probability
tending to one on which $J_m/n=o(1)$ and the sum is at most $m^{-1/2}$.
Remove also the null set of exceptional conditional flows for the finitely
many parameters and nodes. For each remaining environment we obtain
\[
 \max_i P_{m,i}(E_i\mid\mathcal E_m)\le m^{-1/2}+A_* .
\]
The polynomial calculation applies to the velocities still to be sampled.
Thus given \emph{any} environment in this set, the laws of all velocity
subsets of size at most $K_m$ agree exactly, even if the labels are chosen
as a function of the environment. Only the $J_m$ interior velocities need
be sampled. The uniform bound permits the same finite-net selection for
every prescribed limiting law, with the very same environments. Along
a further subsequence the exceptional probabilities can be made summable,
so almost every sequence under any coupling of the environment laws is
eventually good. The entropy assertions below concern the original
ensembles before fixing the environment.

\paragraph{One coupling, before and after conditioning.}
First fix the finite nets, counts, diameters, correction orders,
and good sets for all $m$ without using $\Pi$. Write $i_m(u)$ for the
least nearest index to the path $u$ in the finite net of regular
approximations in $d_*$, and $\Lambda_m$ for the common environment
law. For $e$ in this environment space write $I(e)$ for the labels
inside the ball. For any $\Pi$, use the following probability measure
on paths $u$, environments $e$, parameters $p$ and remaining velocities:
\[
 \Pi(du)\,\Lambda_m(de)\,\nu_{i_m(u)}(dp)
       \prod_{j\in I(e)} k_{m,p}(x_j,v_j)\,dv_j .
\]
The product is a Borel kernel on the finite disjoint union indexed by
$I(e)$: on each piece it has the displayed measurable density.
The nearest-index map is Borel and there are only finitely many
parameter atoms. Complete the configuration using $e$ and apply
the measurable elastic motion. On the exceptional null set one
can define the process arbitrarily. The configuration marginal is
precisely $\int P_{m,i_m(u)}\,\Pi(du)$, the mixture treated in
the entropy calculation. The conditional kernel for fixed $e$ is
the same display with $\Lambda_m(de)$ removed. Its target law
remains $\Pi$. On the common good set the error probability for
the selected regular path is at most $m^{-1/2}+A_*$ for every
$\Pi$, and the net error tends uniformly to zero. Integration adds
at most the probability of the complement. Thus a single construction
gives both conclusions, including the uniformity over all choices
of $\Pi$. If desired, sample one $u$ first and take conditionally
independent draws from these kernels over $m$.

\paragraph{Quadratic Wasserstein convergence.}
Suppose all limiting paths under consideration conserve energy with
the same initial value, as in the kinetic construction. For the normalized
empirical probabilities the convergence just obtained also holds locally
uniformly for the quadratic Wasserstein distance. To see this, consider
any successful sequence of preparations with target paths in the compact
family and errors tending to zero in $d_*$. Pass to a subsequence on
which the target paths converge locally uniformly weakly. The initial
velocity support is uniformly bounded, so the initial second velocity
moments converge. They remain constant at all times. It follows that the
squared speeds are uniformly integrable on each compact time interval:
otherwise take a violating sequence of times, extract a convergent time
subsequence and use weak convergence together with convergence of the
second velocity moments there. This applies to the target paths as well.
In Euclidean space let $R_0$ bound the initial positions. For $R>4R_0$,
on $|x_i(t)|>R$ and $t\le T$ the integral of $|v_i|$ over times in
$[0,T]$ where $|v_i|>R/(4T)$ is at least $|x_i(t)|/2$. Hence
\[
 \sup_{t\le T}\frac1n\sum_i |x_i(t)|^2\mathbf{1}_{|x_i(t)|>R}
 \le 4T\int_0^T \frac1n\sum_i |v_i(u)|^2
                   \mathbf{1}_{|v_i(u)|>R/(4T)}\,du .
\]
The right side tends uniformly to zero. The same spatial tail conclusion
holds for the entire target family: approximate each target by successful
particle paths as above and use lower semicontinuity of the displayed
tail functional. Uniform velocity tails for all such approximating
sequences follow by the same compactness contradiction. Weak convergence
and the two tail bounds imply the assertion by the second-moment
criterion, testing any sequence of times in $[0,T]$. This argument also
applies after the environment has been fixed on the common good set.

\paragraph{Entropic chaos.}
Fix any continuous strictly positive probability density $w$ on phase space.
Let $Z_m$ be the probability of positional nonoverlap for the independent
sample of size $n$ with density $b_m/a_m$. Given any allowed first $j$
positions, they forbid mass at most $H_m j\varepsilon^3$ for the next
one, where $H_m$ is finite at fixed level. We can require in the preceding
choice of diameter that $H_m n\varepsilon^3=o(1)$ along the levels. It follows
that $0\le-\log Z_m/n\le 2H_m n\varepsilon^3=o(1)$.
The one-label density $q_{m,p}$ under $C_{m,p}$ is bounded by
$g_{m,p}/(1-H_m n\varepsilon^3)$ by integrating the $n$th position last.
The same argument with the last $r$ labels bounds their joint density by
$g_{m,p}^{\otimes r}(1-H_m n\varepsilon^3)^{-r}$.
Both measures have mass one, so the latter bound gives convergence in total
variation to $g_0^{\otimes r}$ for each fixed $r$, uniformly in $p$.

For the entropy we have exactly
\[
 \frac1n D(C_{m,p}\Vert w^{\otimes n})
 =-\frac{\log Z_m}{n}+\int_Z q_{m,p}\log(g_{m,p}/w)\,dz .
\]
In this integral zero densities are ignored. Replacing $q_{m,p}$ by
$g_{m,p}$ costs $o(1)$ uniformly in $p$. For the positive part of the
logarithm use the one-label upper bound, convergence in total variation,
and impose, when choosing the diameters, that
$H_m n\varepsilon^3\log^+(\sup_{p,z}g_{m,p}(z))$ tends to zero.
This supremum over the common compact support is finite at each level,
and $w$ has positive minimum on that compact set.
For the negative part truncate at height $L$ and use
$x|\log x|\mathbf{1}_{x<e^{-L}}\le C e^{-L/2}$ against $w$, for
$x=g_{m,p}/w$, with the same one-label upper bound.
Convexity for the resulting product entropies and the endpoint assumptions
give the required upper bound $D(g_0\Vert w)$ for the limsup, also for
arbitrary mixtures. For the lower bound use entropy superadditivity relative
to a product and lower semicontinuity of the one-label relative entropy.
Consequently for any mixture $P_m$ of the corrected laws,
\[
 \frac1{n_m}D(P_m\Vert w^{\otimes n_m})\longrightarrow D(g_0\Vert w).
\]
The same calculation and the entropy chain rule give
$D(P_m\Vert (P_m^{(1)})^{\otimes n_m})/n_m\to0$, where $P_m^{(1)}$
denotes its actual one-label marginal. This conclusion permits the
limiting initial density to vanish on sets of positive measure.

\paragraph{Conclusion of the proof of Theorem~\ref{thm:selection}.}
Take the paths of Section~\ref{sec:jets} with the strong compactness
proved in Section~\ref{sec:gas-strong}. Their common datum has
positive mass, and its jet amplitudes on sets of positive measure
grow without bound. The hypotheses at the start of
Section~\ref{sec:fixed-gas} hold with $p=\theta$, using the
common smoothing of Section~\ref{sec:regular-approximation}.
Take the ball of radius $s_N/2$ and the finite sets of parameters
approximating $\mathcal K$ on $[0,m]$. The two ends used for the
entropy calculation are the data with $\theta=0,1$, while all
parameters used for kinetic approximation lie below
$L_0T^{p_\mathrm{c}}\sqrt{s_N}$, with $p_\mathrm{c}$ the cap exponent.
Normalizing $L_t$ to mass one multiplies it by $M/n_m\to1/a_0$.
The finite-net coupling therefore gives (ii) and (iii), with the
entropy statement following by \emph{adding}
$\int P_m^{(1)}\log w$ to $n_m^{-1}D(P_m\Vert w^{\otimes n_m})$.
Indeed relative entropy subtracts the reference logarithm, and
$\log w$ is bounded on the common compact initial support. For (iv) take the selected
index before the moment correction. The conditional count argument
and the same convergence proof apply to this conditioned product.
This completes the proof.\hfill$\square$

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and/or steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}